\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,booktabs,microtype}
\usepackage[margin=0.95in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{An affine upper bound for the McMahon--Manto recurrence}
\author{Aafi Khan Malek\\\small Independent researcher}
\date{6 December 2026}
\begin{document}
\maketitle
\begin{abstract}
McMahon and Manto observed that the ratio $a_n/n$ in OEIS A400485 appears
to lie between 1 and about 3.66. We prove $n\le a_n\le(11n-27)/3$ for
$n\ge9$. Both the threshold 9 and the subtraction 27 are sharp for this
inequality. The bound also absorbs arbitrary starting values after a
logarithmic number of steps. A family of restarts attains equality after
arbitrarily long runs, establishing the optimal uniform slope for that family.
For the original orbit we give an equivalent condition on its sequence of
halvings. Its two initial halvings recur in logarithmic windows. A
fixed-orbit replay exhibits sixteen consecutive repetitions of the full block.
\end{abstract}

\section{Four parity states}
Start at $a_1=1$. At index $n$ with value $x$, form $s=x+n+1$. At index
$n+1$ take $s$ if it is odd and $s/2$ if it is even \cite{oeis}.
The source describes the upper ratio approximately. A literal ceiling of
$3.66$ is first exceeded at $n=2426$, where $a_n=8883$.

\begin{theorem}\label{th:bound}
For every $n\ge9$, \quad $n\le a_n$ \quad and \quad $3a_n+27\le 11n$.
At $n=8$ the upper inequality fails. Equality holds in the upper
inequality at $n=42$ and in the lower inequality at $n=14$.
\end{theorem}
\begin{proof}
If $x\ge n$, then $s\ge2n+1$. In the even case $s\ge2n+2$, so either
update gives a value at least $n+1$. This proves the lower bound by induction.

For the upper bound use the following four inequalities. The letters record
the parity of the index and the value, in that order. A nonnegative integer
$r$ denotes an allowed excess over the displayed bound.
\begin{center}
\begin{tabular}{ccll}
\toprule
State & Inequality & Next operation & Possible next states\\
\midrule
EE & $9x+38\le15n+r$ & retain sum & OO\\
OO & $9x+53\le24n+r$ & retain sum & EO\\
EO & $9x+77\le33n+r$ & halve sum & OE, OO\\
OE & $9x+55\le21n+r$ & halve sum & EE, EO\\
\bottomrule
\end{tabular}
\end{center}
Substitution preserves the bounds with excess $r$ on a retained sum and
$\lfloor r/2\rfloor$ on a halving. For example the EO bound gives
$9(s/2)+55\le21(n+1)+r/2$, the OE bound, which also implies the looser
OO bound at that index. From OE the halving gives the EE bound, which
implies the EO bound for $n+1\ge9$. On retained sums the bounds transform
directly into the next row.

At $n=9$, $a_9=15$ satisfies the OO bound with $r=0$. In state EO,
$33n-9x$ is an odd multiple of 3 at least 77, hence at least 81.
In the other states $n\ge9$ gives $3x+27\le11n$ directly.
The sharpness checks are $a_8=21$, $a_{42}=145$, and $a_{14}=14$.
\end{proof}

\newpage
\section{Arbitrary starts and an extremal family}
Write $X_j(n,x)$ for the value after $j$ steps from index $n$ and value $x$.
Thus the index of this value is $n+j$.

\begin{theorem}
Let $n\ge9$ and $x\ge0$. If $2^t>9x+77$, then every $j\ge3t$ satisfies
$3X_j(n,x)+27\le11(n+j)$.
\end{theorem}
\begin{proof}
Start with excess $r=9x+77$, which satisfies every applicable initial
inequality. In three consecutive updates at least one sum is halved.
Indeed a retained sum is odd, so retaining the following sum requires
an even increment. The next increment is then odd and forces a halving.
After $3t$ steps the excess is at most $\lfloor r/2^t\rfloor=0$.
The four inequalities preserve zero excess thereafter.
\end{proof}

\begin{theorem}\label{th:restart}
For each $h\ge0$ let $n=(28+2\cdot4^h)/3$, $j=4h+2$, and $N=n+j$.
Starting at $x=n+2$ gives the exact equality $3X_j(n,x)+27=11N$.
In particular every rational slope below $11/3$ is exceeded by such runs
with both their starting index and elapsed time arbitrarily large.
\end{theorem}
\begin{proof}
The starting index is an even integer since $4^h\equiv1\pmod3$.
It satisfies
\[
                 9x+38+4\cdot4^h=15n.                         \tag{1}
\]
For any even $n$ satisfying (1) with $h>0$, reduction modulo 8 gives
$x\equiv2-n\pmod8$. Hence the next four sums are retained, retained,
halved, and halved. Explicitly the new values are
\[
 x+n+1,\quad x+2n+3,\quad (x+3n+6)/2,\quad y=(x+5n+14)/4.
\]
The fourth value is even. Substitution gives $9y+38+4\cdot4^{h-1}=15(n+4)$.
This reduces (1) to the same equation with $h$ decreased by one.
At $h=0$ we have $9x+42=15n$ with $n$ and $x$ even. Two retained sums
give $x+2n+3$ at index $n+2$, exactly meeting the stated bound.
The final ratio is $11/3-9/N$ and $N$ tends to infinity.
\end{proof}

\paragraph{Oscillation on the original orbit.}
Let $r_m=a_m/m$. For $n\ge9$ and $2^h>3n$ there is an $m$ with
$n\le m<n+h$ and $r_{m+1}-r_m\ge1-4/(m+1)$.
Indeed $a_i-i+1$ is exactly halved at every halving update.
At $i=n$ this positive integer is at most $3n$ by Theorem~\ref{th:bound},
so $h$ consecutive halvings are impossible. At a retained sum the jump
is $1-a_m/[m(m+1)]$, which gives the claim. In particular the limiting
upper and lower ratios differ by at least one.

\newpage
\section{A criterion on the original orbit}
Write $H$ for a halving update and $R$ for retaining the sum. A block
starting at $n$ records the four updates ending at $n+1,\ldots,n+4$.
\begin{theorem}
For the orbit starting from $a_1=1$, $\limsup_{n\to\infty}a_n/n=11/3$
if and only if for every $h$ and every $T$ some index $n\ge T$ starts
$h$ consecutive copies of $HHRR$.
\end{theorem}
\begin{proof}
Put $D(n)=33n-9a_n-77$. Theorem~\ref{th:bound} gives $D(n)\ge4$
for $n\ge9$. A block $HHRR$ gives
$4a_{n+4}=a_n+11n+33$, hence $4D(n+4)=D(n)$.
Every other four-step block ending at $m=n+4$, for $n\ge40$,
satisfies $D(m)\ge m$. Indeed, if the last two updates retain their sums
then $m$ is even and $a_{m-2}$ is even. The update producing that even
term must halve, and its even increment forces $a_{m-3}$ to be even
as well. This forces both preceding halvings. Otherwise the last step
halves, or a halving precedes the final retained sum. Using
$a_i\le(11i-27)/3$ before that halving gives $a_m\le10m/3$ in
either case, so $D(m)\ge3m-77\ge m$.

After $h$ consecutive blocks the final defect is at most $33n/4^h$.
Since $11/3-a_m/m=(D(m)+77)/(9m)$, arbitrarily long late runs imply
the claimed upper limit. Conversely, if the upper limit is $11/3$,
choose $m$ arbitrarily large with $4^hD(m)<m/2$ and
$n=m-4h\ge\max(T,40,m/2)$. The final block must be $HHRR$, since
otherwise $D(m)\ge m$. Its predecessor has defect $4D(m)$. Repeating
the same argument backwards forces all $h$ blocks.
\end{proof}

There is also a test at the starting index alone. For $n\ge40$ and
$h\ge1$, a run of $h$ blocks begins at $n$ exactly when $n$ is even
and $2\cdot4^h$ divides $D(n)$. For one block the parity tests give
$n$ even and $a_n+3n+5\equiv0\pmod8$. At an even index this congruence
is equivalent to $8\mid D(n)$. Each successful block preserves evenness
of the index and divides the defect by four, proving the test by induction.

An exact scan through $10^8$ found the longest run of 13 blocks ending
at $n=93\,837\,874$, where $a_n=344\,072\,193$.
This is also the closest ratio for $9\le n\le10^8$; its shortfall is
$35/(3n)$, about $1.24\times10^{-7}$. Lean directly evaluates the
smaller witness $a_{12414}=45509$. The unbounded occurrence of the
blocks on this particular orbit remains open here.

\newpage
\section{What the divisibility test forces}
If $h\ge1$ blocks start at $n\ge40$, then $4^{h+1}+86\le24n$.
Indeed $D(n)/(2\cdot4^h)$ is a positive integer. Since $D(n)\equiv1$
and $4^h\equiv1\pmod3$, that quotient is $2$ modulo $3$. Also
$n$ is even and $a_n$ is odd, so $a_n\ge n+1$.
Together these facts give $4^{h+1}\le D(n)\le24n-86$.

\begin{theorem}
For even $n\ge40$ and $2^h>3(n+2)$ there is a $j\le h$ such that two
successive halvings begin at $n+2j$ on the original orbit.
\end{theorem}
\begin{proof}
For $m\ge9$ the orbit avoids $a_m=2m-5$ at odd $m$ and $a_m=3m-7$ at
even $m$. The base is $a_9=15$. To reach the odd line by retention would
require $a_{m-1}=m-5<m-1$. To reach the even line by halving would
require $a_{m-1}=5m-14$, above Theorem~\ref{th:bound}. Each remaining
possibility has its predecessor on the other line, proving exclusion by
induction.

For even $m$, write $E(m)=|3m-7-a_m|$. If neither the pair at $m$ nor
the pair at $m+2$ is $HH$, the second pair is $HR$. Indeed, if the
second pair starts with $R$, then $a_{m+2}$ is even. This forces the
previous update to halve. Its even increment forces $a_{m+1}$ even as
well, forcing the first update to halve. The $HR$ rule gives
$2a_{m+4}=a_{m+2}+3(m+2)+5$, hence $2E(m+4)=E(m+2)$.
If all $h+1$ pairs avoided $HH$, iteration would give
$2^hE(n+2h+2)=E(n+2)\le3(n+2)$. Line exclusion makes the left-hand
factor $E(n+2h+2)$ positive, a contradiction.
\end{proof}

\begin{center}
\begin{tabular}{rrrr}
\toprule
Blocks & First starting index $n$ & $a_n$ & $D(n)/4^h$\\
\midrule
14 & 182842696 & 551118563 & 4\\
15 & 4940022444 & 11193746087 & 58\\
16 & 15789912388 & 24491044223 & 70\\
\bottomrule
\end{tabular}
\end{center}
These first occurrences use the divisibility test at all even starting
indices through $16\cdot10^9$. No start of 17 blocks occurred in that
range. The first row gives another exact contact with the upper line:
$a_{182842752}=670423415$. The last row ends at $m=15789912452$ with
$a_m=57896345641$, just $49/(3m)$ below $11/3$ in ratio.

\newpage
\section{An obstruction to a proof by the seed residue}
\begin{theorem}
For every $k$ and $T$ there is a seed $s>T$, $s\equiv1\pmod{2^k}$,
whose trajectory eventually alternates between $2m-5$ at odd indices
$m$ and $3m-7$ at even indices. Its limiting upper ratio is $3$.
\end{theorem}
\begin{proof}
After the first $k$ halvings on the seed-one trajectory, starting instead
at $1+2^kq$ adds exactly $q$ to the value, for every $q\ge0$.
Indeed an even shift preserves the parity test. It passes unchanged
through retained sums and is divided by two on a halving. At least one
halving occurs every three updates, so the specified index $n$ exists.
The attainable values there are precisely the tail $a_n,a_n+1,\ldots$
as $q$ varies.

Choose an odd $M$ sufficiently large, and take $y=2M-5$ at index $M$.
Whenever $y\ge i$ at index $i$, the natural predecessor $2y-i$ is at
least $y$ and steps to $y$ by halving. Lifting in this way back to
index $n$ gives a value at least $2M-5$. Choose the corresponding $q$
in the tail; increasing $M$ makes the initial seed arbitrarily large.
Starting at $2M-5$, direct substitution gives $3(M+1)-7$ and then
$2(M+2)-5$. Induction gives the asserted alternating formulas.
\end{proof}
Thus agreement with seed 1 in any fixed number of low binary digits
allows eventual trajectories with no late $HHRR$. The value-dependent
divisibility criterion of Section 3 still applies to the actual orbit.
Its unbounded divisibility along that orbit is the unresolved step.

\paragraph{Verification.}
Lean 4.36.0 checks both bounds, the exact finite witnesses, transient
absorption, the restart family and the original-orbit equivalence using its standard library.
An independent Python replay reproduces the complete 10,000-term OEIS
table and tests Theorem~\ref{th:restart} through $h=100$.
The three large input values in the table are computed both by compiled
Lean from the seed 1 and by an integer C replay in the variable $a_n-n$.
The kernel checks the run lengths and resulting terms conditional on those input
values. The double-halving theorem is unconditional.
OpenAI Codex assisted with the search, proofs, formalization and writing.


\begin{thebibliography}{1}
\bibitem{oeis} J.~C. McMahon and V.~Manto, \emph{OEIS A400485} (2026).
\url{https://oeis.org/A400485}.
\end{thebibliography}
\end{document}